\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb}
\usepackage[hmargin=1.16in,vmargin=1.06in,letterpaper]{geometry}
\usepackage{xcolor,needspace}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\hypersetup{pdftitle={Two-generator counterexamples to the class-breadth conjecture for odd primes},pdfauthor={Mingchang Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F_p}
\DeclareMathOperator{\cl}{cl}
\title[Two-generator counterexamples to the class--breadth conjecture]{Two-generator counterexamples to the class--breadth conjecture for odd primes}
\author{Mingchang Liu}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
For each odd prime $p$, we construct finite two-generator $p$-groups of derived length three whose nilpotency class exceeds their breadth by an arbitrarily large amount. This disproves the bound $b+1$ in Problem~14.95 of the Kourovka Notebook, where $p^b$ is the largest conjugacy class size. A twisted cyclic shift produces long commutators, and a norm identity bounds the sizes of conjugacy classes.
\end{abstract}
\maketitle

\section{Introduction}
For a finite $p$-group $G$, let $\cl(G)$ denote its nilpotency class and let $p^{b(G)}$ be the size of its largest conjugacy class. In 1969, Leedham-Green, Neumann and Wiegold~\cite{LNW} conjectured that $\cl(G)\le b(G)+1$. V. Felsch~\cite{VF} computed a counterexample for $p=2$. W. Felsch, Neub\"user and Plesken~\cite{FNP} constructed $2$-groups for which $\cl(G)-b(G)$ is unbounded. Eick, Newman and O'Brien~\cite[Lemma~4.1]{ENO} later gave a two-generator example of order $2^{19}$, class $15$, and breadth $13$. Problem~14.95 of the Kourovka Notebook~\cite{Kourovka} asks whether the inequality holds for odd primes.

\begin{theorem}\label{thm:main}
For each odd prime $p$ and each integer $M$, there is a finite $p$-group $G$ on two generators, of derived length three, with $\cl(G)-b(G)>M$.
\end{theorem}

A cyclic group has breadth zero and class at most one. The conjectured inequality holds for metabelian $p$-groups~\cite{ENO,LNW}. Thus both the generator number and the derived length in Theorem~\ref{thm:main} are as small as possible. Counterexamples to the Lie algebra analogue over every finite field were already known~\cite{ENO}. For torsion-free finitely generated nilpotent groups the analogous inequality holds when breadth is measured by the Hirsch colength of centralizers~\cite{EFA,MS}. Skutin's Conjecture~1 implies $\cl(G)\le b(G)+1$ for odd $p$~\cite[Proposition~1]{Skutin25}, so our examples also disprove it. For a related bound on the relative nilpotency class in a semidirect product, see~\cite[Theorem~1]{Skutin}.

The generators act on $q=p^a$ copies of $\F[t]/(t^L)$, where $a\ge1$ and $L\ge4$. One cycles the coordinates, applying $t\mapsto t/(1+t)$ when it returns to coordinate zero. The other acts only in coordinate zero, by $f\mapsto 1+(1+t)f$. The substitution gives a commutator that acts as a translation with leading term $-t^2$ in coordinate zero. From there, each block of $q$ commutators raises the degree by one. The last nonzero term has weight $qL$, the maximum allowed by the affine action.

Let $B$ be the subgroup generated by the conjugates of the affine generator under the shift. Its derived subgroup consists of all translations divisible by $t^2$ in every coordinate and hence has codimension $2q$ in the full translation space. The tuple that applies $f\mapsto 1+(1+t)f$ in every coordinate attains the largest class size in $B$ under conjugation by the full group. For elements outside $B$, the $p$ images of $1+t$ under the substitution have product one. This bounds the orders of the linear parts independently of $L$, so these elements centralize many translations. For fixed $q$ and sufficiently large $L$, the breadth is $q(L-2)+a+1$ and the gap is $2q-a-1$. Section~\ref{sec:growth} determines its sharp order of growth within this family.

\Needspace{6\baselineskip}
\section{The affine group in one coordinate}\label{sec:local}
Fix an odd prime $p$ and an integer $L\ge4$, and put $R=\F[t]/(t^L)$. The substitution $\sigma(t)=t/(1+t)$ defines an automorphism of $R$. Indeed $\sigma^j(t)=t/(1+jt)$, and the quadratic coefficient shows that $\sigma$ has order $p$. Put $v=1+t$, and let $U\le R^\times$ be generated by $v_j=\sigma^j(v)$ for $0\le j<p$.

\Needspace{4\baselineskip}
For a unit $w$, write $\mathcal N(w)=\prod_{j=0}^{p-1}\sigma^j(w)$. For $v$ we obtain
\begin{equation}\label{eq:norm}
 \mathcal N(v)=\prod_{j=0}^{p-1}v_j
 =\prod_{j=0}^{p-1}\frac{1+(j+1)t}{1+jt}=1 .
\end{equation}
By \eqref{eq:norm}, any $p-1$ of the $v_j$ generate $U$. Multiplicativity and $\sigma$-invariance of the norm give $\mathcal N(w)=1$ for every $w\in U$. Writing $m=\lceil\log_p L\rceil$, we have $(1+tf)^{p^m}=1$ for $f\in R$, and consequently
\begin{equation}\label{eq:u}
 p^m\le |U|\le p^{(p-1)m}.
\end{equation}
The lower bound follows because $v$ has order $p^m$.

Write $(u,h)$ for the affine map $f\mapsto u+hf$, so $(u,h)(w,k)=(u+hw,hk)$. Put
\[
 c_j=(1,v_j),\qquad F=\langle c_0,\ldots,c_{p-1}\rangle,\qquad V=t^2R .
\]
We regard $R$ and its ideals as groups of translations. We use the commutator convention $[g,h]=g^{-1}h^{-1}gh$.

\begin{lemma}\label{lem:local}
The derived subgroup and the translation subgroup of $F$ both equal $V$. If $(u,h)\in F$ and $h\equiv1\pmod{t^2R}$, then $u\in V$. The conjugacy class of $c_0$ in $F$ is $c_0V$.
\end{lemma}
\begin{proof}
On $R/t^2R$ all the generators induce the same affine map $(1,1+t)$. Its $n$th power is $(n+\binom n2t,1+nt)$. Since $p$ is odd, both the map and its multiplier have order $p$. The cyclic group generated by this reduced map therefore projects injectively onto its multiplier group. In particular, an element of $F$ whose multiplier is $1$ modulo $t^2$ has translation in $V$.

For commuting multipliers, the commutator is the translation
\begin{equation}\label{eq:comm}
 [(\alpha,h),(\beta,k)]=h^{-1}k^{-1}\big((h-1)\beta-(k-1)\alpha\big).
\end{equation}
Since $v-\sigma(v)=t^2/(1+t)$, the translation $\eta=[c_0,c_1]$ satisfies $\eta\equiv t^2\pmod{t^3R}$. Commutation with $c_0^{-1}$ multiplies a translation by $t$. Thus $F'$ contains $\eta,t\eta,\ldots,t^{L-3}\eta$, a basis of $V$ by their successive initial degrees. The abelian multiplier group and the calculation modulo $t^2$ give the other inclusions $F'\le F\cap R\le V$.

All conjugates of $c_0$ lie in $c_0V$. Conjugating $c_0$ by $c_1$ gives $c_0[c_0,c_1]$, adding $t^2$ to its translation part modulo $t^3R$. Since $c_1$ acts trivially on $V/t^3R$, its powers give all $p$ possible quadratic coefficients. For each such coefficient, conjugation by translations in $V$ supplies all higher terms because $(v-1)V=t^3R$. The $F$-class is therefore the whole coset $c_0V$.
\end{proof}

\section{Two generators and the nilpotency class}
Let $q=p^a$ with $a\ge1$ and put $A=R^q$, of dimension $N=qL$ over $\F$. Write $e_i$ for the coordinate vectors, numbered from $0$ to $q-1$. Define the linear shift $x$ by
\[
 x(e_i f)=e_{i+1}f\ (i<q-1),\qquad x(e_{q-1}f)=e_0\sigma(f).
\]
Let $y$ be the linear map multiplying coordinate zero by $v$ and fixing the others. Identify $A$ with the translations of its affine group. We use two generators,
\[
                       G=\langle x,z\rangle,\qquad z=(e_0,y).
\]
Thus $z$ acts as $c_0$ in coordinate zero. The power $x^q$ applies $\sigma$ in every coordinate. The conjugate $x^{jq+i}zx^{-(jq+i)}$ acts as $c_j$ in coordinate $i$ and fixes the other coordinates, for $0\le i<q$. Moreover $x$ normalizes $F^q$, since $\sigma$ permutes the $c_j$ when applied to both entries. These conjugates generate $B=F^q$, so $G=B\langle x\rangle$. Let $W=G\cap A$ be the translation subgroup. To identify $W$, first observe that $U^q\cap\langle x\rangle=1$ as groups of linear maps. A power of $x$ in $U^q$ must preserve each coordinate, so it is a power of $x^q$. The substitution on each coordinate fixes $1$ and hence can only be multiplication by the unit $1$. Taking linear parts now gives $F^q\cap\langle x\rangle=1$ and $W\le F^q$. Hence
\begin{equation}\label{eq:structure}
 G=B\rtimes\langle x\rangle,\qquad
 W=V^q,\qquad |G|=p^{q(L-2)}|U|^q\,pq .
\end{equation}
Indeed $|x|=pq$ and $|F|=|V|\,|U|$ by Lemma~\ref{lem:local}. Thus $G$ is a $p$-group.

\Needspace{6\baselineskip}
\begin{proposition}\label{prop:class}
The group $G$ has class $qL$ and derived length three.
\end{proposition}
\begin{proof}
Let $\gamma_i(G)$ denote the lower central series, with $\gamma_1(G)=G$. A degree-two translation in coordinate zero will give a commutator of weight $qL$ if we can produce it at weight $2q+1$. Put
\[
             r=[z,\underbrace{x^{-1},\ldots,x^{-1}}_{2q-1}]=(u,k),
\]
with commutators taken from the left. This element lies in $B$. The first $q$ commutators produce a quadratic term in its multiplier. The next $q-1$ add to the weight while preserving that term in coordinate zero. Commuting once more with $z$ will isolate it as a translation. Modulo $t^3R$ the multiplier group is elementary abelian, since $(1+d)^p=1+d^p\equiv1$ for $d\in tR$ and $p\ge3$. On these tuples $X(k)=xkx^{-1}$ acts by
\[
 X(k_0,\ldots,k_{q-1})=(\sigma(k_{q-1}),k_0,\ldots,k_{q-2}).
\]
A commutator with $x^{-1}$ replaces a multiplier $k$ by $k^{-1}X(k)$, or $(X-I)k$ in additive notation. We start with the multiplier of $z$, namely $v$ in coordinate zero and the identity elsewhere. The first $q$ applications give $(X-I)^q=X^q-I$ in characteristic $p$. In coordinate zero this replaces $v$ by
\[
             \sigma(v)/v=1-\frac{t^2}{(1+t)^2}\equiv1-t^2\pmod{t^3R}.
\]
Since $\sigma(t^2)\equiv t^2\pmod{t^3R}$, $X$ acts on the degree-two terms by the ordinary cyclic shift. The remaining $q-1$ applications of $X-I$ therefore give $I+X+\cdots+X^{q-1}$, by the identity $(s-1)^{q-1}=1+s+\cdots+s^{q-1}$ over $\F$. Thus each multiplier of $k$ is $1-t^2\bmod t^3R$. Lemma~\ref{lem:local} now gives $u\in t^2A$, since each multiplier is $1$ modulo $t^2R$.

By \eqref{eq:comm}, $w=[r,z]$ is supported in coordinate zero and equals $e_0 f$ with $f\equiv-t^2\bmod t^3R$. Indeed $(k-I)e_0$ supplies the quadratic term, $(y-I)u$ lies in $t^3A$, and the inverse multipliers have constant term one. Thus $w$ is a translation in $\gamma_{2q+1}(G)$.

On a translation, commutation with $x^{-1}$ and $z^{-1}$ applies $T=x-I$ and $D=y-I$, respectively. Since $T^{q-1}=I+x+\cdots+x^{q-1}$, its action on coordinate zero involves no wraparound. For $\rho\in R$ we obtain
\[
        e_0\rho \ \xmapsto{\ T^{q-1}\ }\ \sum_{i=0}^{q-1}e_i \rho
             \ \xmapsto{\ D\ }\ e_0t\rho .
\]
Each block $DT^{q-1}$ uses $q$ commutators to introduce one more power of $t$. Starting from $w=e_0f$ with $f\equiv-t^2\pmod{t^3R}$, we get
\[
 w\ \xmapsto{\ (DT^{q-1})^{L-3}\ }\ -e_0t^{L-1}
 \ \xmapsto{\ T^{q-1}\ }\ -\sum_{i=0}^{q-1}e_it^{L-1}\ne0.
\]
This nonzero commutator has weight $(2q+1)+q(L-3)+(q-1)=qL$. Conversely the faithful affine action on $A$ embeds $G$ into $\operatorname{GL}_{N+1}(\F)$. By Sylow's theorem its image lies in a conjugate of the upper unitriangular group, which has class $N$.

The linear image of $G$ is abelian-by-cyclic, so $G''\le W$ and $G'''=1$. Both $w$ and $[z,x^{-1}]$ lie in $G'$. The latter has multiplier $v^{-1}$ in coordinate zero and does not centralize $w$, since $(v^{-1}-1)f\equiv t^3\bmod t^4R$ and $L\ge4$. Hence $G''\ne1$.
\end{proof}

\section{The largest conjugacy class}
\begin{proposition}\label{prop:breadth}
For all $L\ge4$, one has $b(G)\ge q(L-2)+a+1$. Equality holds whenever
\[
                  \left\lceil\frac{L-2}{p}\right\rceil\ge(p-1)qm,
                  \qquad m=\lceil\log_p L\rceil.
\]
\end{proposition}
\begin{proof}
Since $B'=W$, each $B$-class has at most $|W|$ elements. A $G$-class contained in $B$ is a union of at most $pq$ such classes. For $h_0=(c_0,\ldots,c_0)$ the $B$-class has size $|V|^q=|W|$ by Lemma~\ref{lem:local}. We show that its orbit under $\langle x\rangle$ has length $pq$. Every nontrivial subgroup of this cyclic $p$-group contains $x^q$, which has order $p$. Conjugation by $x^q$ changes every multiplier of $h_0$ from $v$ to $\sigma(v)\ne v$, whereas conjugation by $B$ preserves the multiplier tuple. Thus the stabilizer of the $B$-class is trivial, and
\begin{equation}\label{eq:attain}
                         |h_0^G|=|W|\,pq .
\end{equation}
This calculation holds for every $L\ge4$. The size condition enters only in the comparison with the other cosets.

To bound the classes outside $B$, we count the translations that commute with an element $g\in G\setminus B$. Its linear part has the form $h=kx^s$, with $k\in U^q$ and $0<s<pq$. Each coordinate returns to itself after $\ell=q/d$ steps, where $d=\gcd(s,q)$. As $x$ normalizes $U^q$, we have $h^\ell=k'(x^q)^{s/d}$ for some $k'\in U^q$. On each coordinate this sends $f$ to $v'\sigma^{s/d}(f)$ with $v'\in U$. The integer $s/d$ is prime to $p$. Indeed, $d$ removes the full $p$-part of $s$ when $q\nmid s$, and otherwise $1\le s/d<p$. The $p$th power multiplies by $\prod_{j=0}^{p-1}\sigma^{js/d}(v')=\mathcal N(v')=1$, because these exponents run through all residues modulo $p$. Thus $h^{p\ell}=1$, and in particular $h^{pq}=1$.

Since $(h-I)^{pq}=h^{pq}-I=0$, every Jordan block of $h-I$ on $W$ has length at most $pq$. Each contributes one dimension to its kernel. The translations in $G$ that commute with $g$ are precisely the fixed vectors of $h$ in $W$, so
\[
 \dim_{\F} C_W(g)=\dim_{\F}\ker((h-I)|_W)
      \ge \left\lceil\frac{\dim_{\F}W}{pq}\right\rceil
      =\left\lceil\frac{L-2}{p}\right\rceil .
\]
Now $|g^G|\le |G|/|C_W(g)|$, so \eqref{eq:u} and \eqref{eq:structure} give
\[
 \log_p|g^G|\le q(L-2)+(p-1)qm+a+1-\left\lceil\frac{L-2}{p}\right\rceil .
\]
Under the stated hypothesis this does not exceed the exponent in \eqref{eq:attain}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $a\ge1$ so that $2p^a-a-1>M$, and set $q=p^a$. For fixed $q$, the hypothesis of Proposition~\ref{prop:breadth} holds for all sufficiently large $L\ge4$. Propositions~\ref{prop:class} and~\ref{prop:breadth} give $\cl(G)-b(G)=2q-a-1$. The two displayed generators are necessary since $G$ is nonabelian.
\end{proof}

\noindent\emph{Example.} For $p=q=3$ and $L=72$, the breadth condition is $\lceil70/3\rceil=24=2\cdot3\cdot4$, giving class $216$ and breadth $212$. To calculate the order, the norm relation gives $U=\langle v,w\rangle$ with $w=\sigma(v)/v$. The initial degrees of $v^i-1$ for nonidentity powers of $v$ are $1,3,9,27$. Since $w-1=-t^2/(1+t)^2$, those for $w$ are $2,6,18,54$. Indeed cubing triples the initial degree until the term vanishes in $R$. Thus $v$ and $w$ both have order $81$ and their cyclic subgroups intersect trivially. Equation~\eqref{eq:structure} gives $|G|=3^{210+24+2}=3^{236}$.

\section{Growth of the gap}\label{sec:growth}
For fixed $p$, all positive gaps in this family are $O_p(\sqrt{b/\log b})$, where $b=b(G)$, and an infinite sequence attains this order. For the sequence, let $a$ tend to infinity and take
\[
        m=a+\lceil\log_p(a+1)\rceil+3,\qquad L=p^m .
\]
Here $\lceil(L-2)/p\rceil=p^{m-1}\ge p^2q(a+1)\ge(p-1)qm$, since $m\le2a+3$. Thus Proposition~\ref{prop:breadth} applies. Now $L\asymp_p qa$, so $b\asymp_p q^2a$ and $\log b\asymp_p a$. The gap $2q-a-1$ is therefore comparable to $\sqrt{b/\log b}$.

To cover the parameters where Proposition~\ref{prop:breadth} gives only a lower bound, consider the class of $x$. Put $\delta=qL-b>0$ and $\mu=\log_p|U|$. The images of $v$ and $\sigma(v)/v$ modulo $t^3$ are independent, by their terms of degrees one and two, so $\mu\ge2$. A tuple in $F^q$ that centralizes $x$ has equal entries, since $x$ shifts each of the first $q-1$ coordinates to the next. Thus $|C_{F^q}(x)|\le |F|$. Since $|F|=p^{L-2+\mu}$, conjugation by $F^q$ alone gives
\[
 b\ge(q-1)(L-2+\mu),\qquad
 \delta\le \min\{2q,\ L-(q-1)(\mu-2)\}.
\]
Here $\delta\le 2q$ follows from \eqref{eq:attain}. If $\mu\le3$, then $\delta\le L\le p^3$ by \eqref{eq:u}. Otherwise $\mu\ge4$ and $L>(q-1)\mu/2$, so $q\le L$ and $q\mu<3L$. Since $\mu\ge\log_p L$ and $b<qL\le L^2$, we have $q^2\log_p b<6qL\le12b$, using $b\ge q(L-2)$ and $L\ge4$. The estimate follows from $\delta\le2q$.

\section*{Concluding remarks}
Fix an odd prime $p$ and write $b=b(G)$. The classical bound $\cl(G)\le\frac{p}{p-1}b+1$~\cite{ENO,LNW} allows an excess proportional to $b$. Does $\cl(G)\le b+o(b)$ hold uniformly over finite $p$-groups as $b\to\infty$? More sharply, is there a constant $C_p$ such that
\[
                 \cl(G)-b\le C_p\sqrt{b/\log b}
\]
for every such group of sufficiently large breadth? The sequence above attains this order of excess.

\subsection*{AI statement}
The author developed this work with assistance from AI models. GPT 6.2 Astra assisted with the construction and exposition, and Claude Fable 5.2 and Gemini 4 Neon assisted with mathematical review. The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}